\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=237mm,headheight=15pt,headsep=7mm,footskip=10mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{174E60}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,pdftitle={Spectral Evolution in Cellular Automata},pdfauthor={Eirik Strøm},pdfsubject={Joint additivity, critical languages and inverse synchronization},pdfkeywords={cellular automata, sofic shifts, preimages, synchronization}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}\newtheorem{ex}[thm]{Example}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\YY}{\mathcal Y}
\newcommand{\UU}{\mathcal U}
\newcommand{\MM}{\mathcal M}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\A}{A^{\ZZ}}

\newcommand{\xr}{Z_{\mathrm{ring}}}
\newcommand{\err}{\mathcal E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\hstar}{h_*}
\newcommand{\sub}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{15pt}
{\LARGE\bfseries\color{ink} Spectral Evolution in Cellular Automata\par}
\vspace{9pt}
{\large Eirik Str{\o}m}\par
\smallskip
{\small Project direction and methodology\enspace $\cdot$\enspace AI use detailed in Section~\ref{sec:formal}}
\vspace{12pt}
\end{center}
\begin{abstract}
For a one-dimensional left-permutive cellular automaton on a finite
alphabet, let $C_t$ count ordered pairs of distinct inputs with the same
$t$-step output on an indexed ring of width $n$, and let $G_t$ count
missing outputs. The inverse pair graphs have a common spectral
radius $\rho$ at all positive depths. Assume $\rho>0$. Write $\YY_t$
for the family of distinct output shifts of critical components at
depth $t$. For fixed $T\ge1$, both $C_T-TC_1$ and $G_T-TG_1$ are
$o(\rho^n)$ as $n\to\infty$ exactly when $|\YY_T|=T|\YY_1|$.
Then every centered preimage bin has exponentially smaller error
through $T$. An irreducible sofic source of entropy at least
$\log\rho$ belongs to $\YY_t$ exactly when no admissible word resets
the depth-$t$ inverse scan.

For $\rho>0$, let $h_t$ be the largest Jordan block size at $\rho$.
At fixed depth, $h_t-1$ is the polynomial exponent in the probability
that a scan of independent uniform output letters remains ambiguous.
If the successive increments of the algebraic multiplicity of $\rho$
are bounded, then $h_{t+P}=h_t+J$ for all sufficiently large $t$
and some integers $P\ge1$ and $J\ge0$. We prove this by reducing
critical paths to weighted walks with a prescribed endpoint.
\end{abstract}

\section{Two ways of counting lost information}\label{intro}
Suppose three different pasts lead to the same present. This creates
six ordered collisions and leaves two excess pasts. Two pairs of pasts
at separate outputs also give two excess pasts, but only four ordered
collisions. On a finite set each excess past accounts for one missing
output. Consequently the number of missing outputs alone cannot tell
these two distributions apart.

Consider a finite alphabet $A$ of size $b\ge2$ and a map $F$ on $\A$ given by
\[
 (Fx)_i=f(x_i,x_{i+1},\ldots,x_{i+w}),\qquad w\ge1.
\]
We assume \emph{left permutivity}. For each fixed right context the
first argument gives a permutation of $A$. We use the declared span $w$,
even if the rule ignores some of the rightmost letters. On a ring of
$n\ge1$ indexed sites write $g=F_n$ for the induced map, with indices
taken modulo $n$. A word and a rotation count separately whenever they
differ. Put $N=b^n$, $M=b^w$ and, for $t\ge0$, set
\[
 d_t(u)=\#(g^t)^{-1}(u),\qquad
 C_t=\sum_{u\in A^n}d_t(u)(d_t(u)-1),\qquad
 G_t=\#\{u:d_t(u)=0\}.
\]
The width is implicit. Time zero gives the identity. Unless stated otherwise, depths are positive integers.

\par\noindent\begin{minipage}{\linewidth}
\pdfbookmark[2]{Example 1.1. A ring shorter than the inverse boundary}{read1}\begin{ex}[A ring shorter than the inverse boundary]\label{tiny}
Take $A=\ZZ/3\ZZ$ and $f(x,r)=x-r$. At width one the three inputs all
map to zero. At width two the indexed inputs $00,11,22$ give $00$,
$10,21,02$ give $12$, and $01,12,20$ give $21$. A second step swaps
$12$ and $21$ and fixes $00$. Thus
\[
\begin{array}{c|cc|cc}
 n & C_1&G_1&C_2&G_2\\ \hline
 1&6&2&6&2\\
 2&18&6&18&6
\end{array}
\]
At width one a two-step inverse boundary has length two. Its two entries
must describe the same site. The marked closed walks below enforce this
constraint automatically.
\end{ex}
\end{minipage}\par

\paragraph{The test.}
Inverting one step from right to left requires guessing $w$ letters at
the right edge. Run two guesses against the same output and discard a
pair as soon as it agrees. The resulting graph is $Q_1$. At depth $t$
the same construction uses $wt$ letters and gives $Q_t$. Count parallel
edges separately. A strongly connected component is \emph{critical} if
its internal spectral radius equals the positive radius of the graph.
Write $\rho=\rho(Q_1)$. We will see that $\rho(Q_t)=\rho$ for all
$t\ge1$.

For each critical component take all bi-infinite output sequences
carried by paths inside it, in increasing spatial order. This set is
a \emph{shift}. Collect the distinct shifts in $\YY_t$ and put
$\YY=\YY_1$, $s=|\YY|$. The size of this family counts languages.
Two components can present the same shift, and two different shifts
can have common points. We write $F^a(Y)=\{F^a(y):y\in Y\}$ for the shift obtained by updating every point of $Y$ a total of $a$ times.

Fix an integer $T\ge1$ before sending $n$ to infinity through
\emph{all} positive widths. For any statistic $V_t$ put
$\err_t(V)=V_t-tV_1$. We call the two conditions
$\err_T(C)=o(\rho^n)$ and $\err_T(G)=o(\rho^n)$ together
\emph{joint additivity at $T$} when $\rho>0$. For a function $\phi$
on the nonnegative integers define
\[
 D_\phi(t)=\sum_u\bigl(\phi(d_t(u))-\phi(1)\bigr),\qquad
 D_a^{\rm bin}(t)=\#\{u:d_t(u)=a\}-N\ind_{\{a=1\}}.
\]
The second formula takes $\phi$ to be the indicator of $a$.
Centering at one removes the contribution of the identity map.

\pdfbookmark[2]{Theorem 1.2. Joint additivity}{read2}\begin{thm}[Joint additivity]\label{main}
Assume $\rho>0$ and fix $T\ge1$. Then $|\YY_T|\le Ts$.
The following conditions are equivalent.
\begin{enumerate}
\item Both $\err_T(C)$ and $\err_T(G)$ are $o(\rho^n)$.
\item For $J_t=C_t-2M G_t$, one has $\err_T(J)=o(\rho^n)$.
\item No $F^a(Y)$ belongs to $\YY$ for $Y\in\YY$ and $1\le a<T$.
\item $|\YY_T|=Ts$.
\item For some $0<\theta<\rho$ one has
$\err_r(D_a^{\rm bin})=O(\theta^n)$ simultaneously for all
$1\le r\le T$ and all $a\ge0$.
\end{enumerate}
In this case $\err_r(D_\phi)=O_\phi(\theta^n)$ through $T$ for
every fixed real-valued function $\phi$, with the fixed rule and horizon implicit.
If condition 3 fails, then
$\err_T(J)\ge c\rho^n$ on all sufficiently large multiples of some
positive integer, for a constant $c>0$.
\end{thm}

For $T=1$ the return test is empty. At $\rho=1$ the integer errors
in condition 5 eventually vanish. The constants can depend on $T$.
In particular, the theorem deals with separate limits at fixed depths.
The lower bound allows either of the two absolute errors in
condition 1 to be the larger one, depending on the width.

Here is the mechanism. A branching fiber can encounter a second defect
at an earlier time. The coefficient $2M$ makes each such encounter
contribute with a definite sign. Encounters have the full exponential
scale exactly when an output language, pushed forward a suitable
number of steps, equals an input language. One more update turns this
into a return of output languages. The proof occupies
Sections~\ref{rings}--\ref{orbit}. Section~\ref{sources} uses the
first appearance of a language to locate a change in inverse recovery.

\paragraph{A second question.}
A ring requires the two boundary guesses to return to their initial
states. On an open stretch we can ask instead how long it takes for
all guesses to agree. The exponential scale is still governed by
$\rho$. A polynomial factor now matters, and it can change with
the iteration depth even when the radius stays fixed.

For $\rho>0$, let $\nu_t$ be the algebraic multiplicity of $\rho$
in $Q_t$, let $h_t$ be the largest Jordan block size at $\rho$,
and set $\nu_0=h_0=0$. Write $c_j=\nu_j-\nu_{j-1}$. For $j\le t$ this counts the
critical components of $Q_t$ whose closed walks encode pairs of pasts
first meeting after $j$ updates. The number $h_t$ is the maximum number of critical components visited by a single path.

\pdfbookmark[2]{Theorem 1.3. Temporal growth of the Perron index}{read3}\begin{thm}[Temporal growth of the Perron index]\label{second}
Assume $\rho>0$. At fixed depth $t\ge1$ the probability that $k$
independent uniform output letters leave at least two possible
final scan states is
\[
                \Theta_t\bigl(k^{h_t-1}(\rho/b)^k\bigr)
                \quad(k\to\infty).
\]
The limit $\gamma=\lim_{t\to\infty} h_t/t$ exists.
If the increments $c_j$ are bounded over all $j\ge1$, there are
integers $t_0,P\ge1$ and $J\ge0$ such that
\[
                 h_{t+P}=h_t+J\quad(t\ge t_0),\qquad J/P=\gamma.
\]
In particular this conclusion holds if $C_t-tC_1=o(\rho^n)$
at every fixed positive depth.
\end{thm}

Why should a collision count say anything about a Jordan block?
A trace records eigenvalues with multiplicity but loses the block
sizes. Counting paths with free endpoints reveals the largest block
size at $\rho$.
The bridge is the sequence $c_j$. Collision additivity at every
fixed depth forces $c_j=c_1$ for every $j$ by
Proposition~\ref{uniform}. The weighted walk description then starts
at layer one (Corollary~\ref{stableC}). Joint additivity at every
horizon therefore suffices. At a single horizon $T$, the argument
controls only the first $T$ layers.

More generally, bounded increments give either stabilization or
growth at a positive rational slope with a periodic correction.
Section~\ref{failure} separates the two additivity tests.
Section~\ref{transfer} compares scans by arranging them in rows.
After Proposition~\ref{uniform}, readers interested in the height
law can go directly to Sections~\ref{stable} and~\ref{periodic}.
The rest of Section~\ref{samples} treats sampling every $p$th iterate.

\paragraph{Relation to earlier work.}
The companion paper~\cite{elementary} computes collision counts,
preimage histograms and spatial rates for nonlinear left-permutive
elementary rules. For the finite map $g^t$, $G_t$ counts the origins
and $C_t/N$ is the coefficient of coalescence in the terminology of
Arney and Bender~\cite[\S1]{abmap}. Counting the $N$ diagonal pairs
as well gives the degree of noninvertibility $1+C_t/N$, whose growth
under iteration was studied by Defant and Propp~\cite[Def.~1 and \S3]{dpmap}.
Here we fix the rule and relate joint additivity as the width grows
to returns of entire shifts. The fixed-depth path estimates in
Theorem~\ref{second} follow from known results. The problem is to
control critical paths across depths.

\section{From rings to directed graphs}\label{rings}

\begin{lem}[Inverse scan]\label{scan}
The iterate $F^t$ is left-permutive on its declared window of length
$wt+1$. At positive depth it has a deterministic inverse scan on
$A^{wt}$.
\end{lem}
\begin{proof}
Fix all letters of the window except its leftmost one. At each update
every letter strictly to the right of the leftmost site is independent
of that site. The new leftmost letter is therefore obtained by a
composition of $t$ permutations. Given the output at $i$ and the
context at $i+1,\ldots,i+wt$, solve for the letter at $i$, prepend it
and delete the last context letter. The new context is the one needed
at $i-1$.
\end{proof}

For binary rules this is the reverse algorithm described by
Wuensche~\cite[\S6.1]{wuensche}, run from right to left. Left
permutivity gives a unique continuation for each initial context.

For a nonempty finite deterministic system with total transitions on
a nonempty finite alphabet, its \emph{pair graph} has vertices the
ordered pairs of different states. Feed the same symbol to both states.
Keep one edge per symbol when the resulting states differ. Let the
adjacency matrix $Q$ act on column functions by summing over outgoing
edges. We use radius zero for the empty graph. A word \emph{resets}
the system when it sends every state to a single state.
Berlinkov~\cite[\S2]{berlinkov} weights surviving pairs for
finite-state sources. Here ordinary word counts suffice. For the
inverse scan, the pair graph is obtained from the equal-label square
of the de Bruijn graph in Sutner~\cite[proof of Thm.~2.1]{sutpair} by reversing
edges and restricting to distinct pairs of contexts. For a survey of pair and
subset diagrams see~\cite{survey}.

\begin{prop}[Paths and marked cycles]\label{trace}
If $m$ is the state count and $a(k)$ counts nonreset words of length
$k$, then
\[
 2a(k)\le\ind^{\!T}Q^k\ind\le m(m-1)a(k),
 \qquad \lim_{k\to\infty}a(k)^{1/k}=\rho(Q).
\]
For the scan of Lemma~\ref{scan} write $Q_t$ for this adjacency. Then
\[
 d_t(u)\le M^t,\qquad C_t=\tr Q_t^n,\qquad
 \limsup_{n\to\infty} C_t^{1/n}=\rho(Q_t).
\]
For all sufficiently large $n$, $C_t>0$ exactly when some cyclic
component of $Q_t$ has period dividing $n$.
\end{prop}

A cyclic component contains a closed walk of positive length. Its period
is the greatest common divisor of the lengths of such walks.
With $b$ equiprobable letters drawn independently, the probability
of nonreset is $a(k)/b^k$. Its exponential rate $\rho(Q)/b$ is
the synchronization parameter computed by Protasov
\cite[Thm.~8]{protasov} using an operator on quadratic forms.

The cyclic count is an immediate specialization of the labeled
de Bruijn trace and tensor-square methods of McIntosh
\cite[eq.~(26) and \S11]{mcintosh}. See also the discussion in~\cite{ancestors}. The boundary functional
matters here. For symbol matrices $A_y$, expansion of
$\tr\bigl((\sum_y A_y\otimes A_y)^n\bigr)$ uses the cyclic trace on both tracks
and gives the sum of squared preimage counts. The equal tracks
contribute $N$. Nobe and Yura~\cite[\S2]{nobe} describe the
periodic word encoding. See also Jen~\cite{jen} and
Gómez Soto~\cite{gomez} for preimage enumeration and construction.

\begin{proof}
A nonreset word admits both orientations of at least one surviving
pair. At most $m(m-1)$ initial pairs are possible. For $m>1$ apply
the matrix spectral radius formula to the sum of absolute entries,
which here counts paths. If $m=1$ there are no surviving pairs.
A nilpotent graph gives zero counts for all sufficiently large lengths.

Mark a cut of the ring and scan the output word in decreasing site
order. A single-track reconstruction closes if and only if its initial
context is a fixed point of the word transition. Indeed, repeat the
closed walk until at least $wt$ letters have been inserted. Every
context then consists entirely of the periodic letters just inserted,
so all identifications at the cut hold, even for $n<wt$. Conversely a
periodic antecedent specifies its unique context at the cut. This
gives the cap. Two different antecedents cannot agree at any context,
since agreement persists for a whole circuit. Counting ordered
distinct fixed points and summing over outputs now gives the trace,
with no division by $n$.

In a cyclic irreducible block of radius $r$ and period $p$, the
Perron--Frobenius theorem gives trace zero off multiples of $p$ and
trace asymptotic to $p r^n$ on the multiples. Sum over the diagonal
blocks in component order. If there are no cycles, every trace is zero.
\end{proof}

A permutation stays bijective under iteration, and a colliding pair
stays together. Thus for every $t\ge1$ the widths with $C_t>0$ are
exactly the zeros of the reversibility sequence of Wang et
al.~\cite{wangwidth} for periodic boundaries. The counts themselves
can change with $t$.

\begin{prop}[Common scale]\label{radius}
Let $L_t=\sum_u d_t(u)\log_2 d_t(u)$ with the zero term set to zero.
For $t\ge1$,
\[
 G_1\le G_t\le tG_1,\qquad 2G_t\le C_t\le M^tG_t,\qquad
 2G_t\le L_t\le 2\log_2(M^t)G_t .
\]
The three limsup $n$th roots equal $\rho(Q_t)=\rho(Q_1)$.
If $\rho=0$, every ring map is a permutation.
\end{prop}
\begin{proof}
The images $g^j(A^n)$ are nested. Deleting an input loses at most
one output, so each successive decrease is at most the first one.
Also $G_t=\sum_{d_t(u)>0}(d_t(u)-1)$ by conservation of the number
of inputs. For integers $2\le a\le M^t$ we have
$2(a-1)\le a\log_2 a$ by convexity and the secant through $1,2$,
and $a\le2(a-1)$. Apply these bounds and the cap term by term.
Comparison with $G_1$ and Proposition~\ref{trace} gives the rates.
At radius zero the one-step graph has no cycle and $C_1=0$ at
every width. Injectivity on a finite ring implies bijectivity.
\end{proof}

For a uniform input, $L_t/N$ is the conditional entropy of the input
given its output, in bits. Its limsup $n$th root is $\rho/b$.
An optimal decoder recovers one input per attained output, so its
error probability is $G_t/N$. Thus $2G_t\le L_t$ is the classical
entropy bound on decoding error~\cite[eq.~(41)]{hrerror}.

To see why a limsup is needed, take $x_i+x_{i+1}+x_{i+2}$ modulo two.
This is elementary rule~150 up to a cyclic shift of the output.
The one-step count follows from the reachability formula of Martin,
Odlyzko and Wolfram~\cite[Thm.~4.2]{mow}. Here it can be seen
directly. A zero output forces the input to repeat with period
dividing three, and a constant solution
must vanish. For $3\nmid n$ the linear map is invertible, while for
$3\mid n$ the two initial letters give four solutions. Thus one
subsequence of widths misses all one-step collisions.

\subsection{The first time two pasts meet}
\begin{prop}[Merger layers]\label{layer}
For a boundary $v\in A^{wt}$ write $p_j(v)$ for the word obtained by
$j$ unwrapped forward updates, each shortening it by $w$. Thus
$p_0(v)=v$ and $p_t(v)$ is empty. Give a pair the layer number
$\min\{j:p_j(v)=p_j(v')\}$. This number never increases along a
surviving scan. The trace of the $n$th power of the induced layer-$j$
block is $C_j-C_{j-1}$ for every $1\le j\le t$.

Let $P_t$ be the monic characteristic polynomial of $Q_t$ with
all factors of the variable removed, and $P_0=1$. Let $H_j$ be the
corresponding polynomial of layer $j$ at depth $j$. Then the layer-$j$
polynomial is $H_j$ at every depth $t\ge j$, and
$P_t=\prod_{j=1}^t H_j$.
\end{prop}
\begin{proof}
Adjoin the solved letter to the old boundary. After $j<t$ updates
of this extended word, its suffix is the old projected boundary, its
prefix the new one. The remaining $t-j$ steps produce the given
output. Left permutivity makes the new projection a function of the
old projection and that output. Hence equality at stage $j$ persists.
At $j=t$ equality is automatic.

A closed path stays in one layer. Equality of projected boundaries at
all cuts is precisely equality of the two intermediate configurations
for $j<t$, since each projected window is nonempty. At $t$ the outputs
already agree. Thus the path counts exactly the pairs meeting for the
first time at $j$. Pairs that have met by $j-1$ still agree at $j$.

All positive power traces of a layer have now been specified
independently of $t$. For nonzero eigenvalues $\lambda$ with algebraic
multiplicities $m_\lambda$, their generating function, starting with
the first trace as constant term, is
$\sum_\lambda m_\lambda\lambda/(1-\lambda z)$.
Its poles and residues determine the multiset. Block triangularity
gives the product. This argument leaves Jordan block sizes undetermined.
\end{proof}

\section{A defect with a fixed sign}\label{defects}
In composing two maps, the multiplicities entering a common fiber
are added. A zero can erase a collision and a multiplicity above one
can create several. We first show how the loss in image size compensates
for every possible cancellation.

\begin{lem}[Defect estimate]\label{defect}
Let $g$ be any endomap of a finite set with one-step fiber sizes at
most $M\ge2$. Use the preceding counts on this set and write
\[
 B_k=\{u:d_k(u)\ne1\},\qquad
 \xr=\{u:d_1(g(u))\ge2\},\qquad E_k=|B_k\cap\xr|.
\]
For $\Delta_k V=V_{k+1}-V_k-V_1$ and $k\ge1$ one has
\[
 \frac{E_k}{M}\le\Delta_k J\le M^2(M^{2k}+3)E_k,
 \qquad |\Delta_k D_\phi|\le K_{M,k,\phi}E_k.
\]
Moreover $\Delta_k G\le0$ and $B_k\subseteq\bigcup_{j=0}^{k-1}g^j(B_1)$.
\end{lem}
\begin{proof}
Group terms by a one-step fiber $\{u_1,\ldots,u_r\}$, and put
$a_i=d_k(u_i)$ and $z=\#\{i:a_i=0\}$. Empty fibers cancel.
For $r\ge1$ the contributions to $\Delta_k C$ and $-\Delta_k G$
respectively are
\[
 \sum_{i\ne l}(a_i a_l-1),\qquad
 z-\ind_{\{z=r\}}=\min(z,r-1).
\]
Indeed the composite fiber has size $\sum_i a_i$, so the internal
ordered pairs cancel and only the cross terms remain. In the second
formula a missing composite output absorbs one of the zeros exactly
when all entries vanish.

Singletons contribute zero. Suppose $r\ge2$. The negative cross terms
have total absolute value $z(2r-z-1)$. For $0<z<r$ this is at most
$2(M-1)z$, and for $z=r$ it is $r(r-1)\le2(M-1)(r-1)$. In either
case the term $2M\min(z,r-1)$ more than compensates. With no zeros
the cross terms are nonnegative and one is positive if any $a_i>1$.
Thus precisely the nonsingleton fibers containing a member of $B_k$
contribute, each by at least one. Each accounts for between one and
$M$ members of the intersection. The cap $a_i\le M^k$ bounds its
contribution above by $M^2(M^{2k}+3)$.

For the general statistic the contribution is
\[
 \phi\Bigl(\sum_i a_i\Bigr)-\phi(r)
       -\sum_i\bigl(\phi(a_i)-\phi(1)\bigr).
\]
It vanishes on singletons and all-unit fibers. Only arguments between
zero and $M^{k+1}$ occur. Finally, if $u$ has a unique immediate
predecessor $v$, then $d_k(u)=d_{k-1}(v)$. Follow this relation
backwards until the first one-step defect, necessarily within $k$
steps for $u\in B_k$.
\end{proof}

The two sets in $E_k$ record different events. An element of $B_k$
has an exceptional past. An element of $\xr$ has a partner at the
next step. Since $\err_T(J)=\sum_{k=1}^{T-1}\Delta_k J$, an encounter
at any one of these times already gives a lower bound on the final
defect. No sign on $\Delta_k C$ is needed.

\subsection{Languages of the competing scans}\label{present}
A shift is a nonempty closed shift-invariant subset of $\A$, with
invariance in both directions. Its language consists of all its finite
contiguous words. A shift is determined by its language. It is
\emph{sofic} when a finite labeled graph presents it by bi-infinite
paths, and \emph{irreducible} when any two words in its language can
be joined by an admissible intervening word. Entropy is the limit of
$k^{-1}\log$ of the number of length-$k$ words, using natural logs.
Existence follows by subadditivity. Call a point \emph{right-transitive}
if every admissible word occurs arbitrarily far to the right.

\begin{lem}[Presentations and avoidance]\label{lang}
Every irreducible sofic shift has a right-transitive point and an
irreducible presentation with a bounded number of paths per word,
uniformly in the length. For such a presentation of radius $\lambda$
the entropy is $\log\lambda$. Forbidding a single admissible nonempty
word leaves at most $K\eta^k$ admissible words of length $k$ avoiding
it, for some $0<\eta<\lambda$. Every proper nonempty subshift has
strictly smaller entropy.
\end{lem}
\begin{proof}
List the words with every word repeated infinitely often. Attach them
successively to a growing admissible block using irreducibility.
Compactness of its two-sided extensions gives the required point.

Trim a presenting graph to its bi-extendible paths. Reading in spatial
order, start from the set of all vertices and update a subset to its
possible successors for the current symbol, dropping empty transitions.
All words read this way are admissible and every admissible word can
be read from the initial set. Following the chosen right ray eventually
stays in a single strongly connected component of this finite graph.
Every admissible word occurs there, so this component presents the
shift. The starting subset and word determine the path.

Path and word counts now differ by at most a fixed factor. Perron
growth gives the entropy. For the deterministic presentation just
constructed, the avoidance bound follows from the entropy sensitivity
theorem of Huss, Sava and Woess~\cite[Thm.~1.1]{hswavoid}. Here is
a direct proof. To exclude a word of length $l$, choose
a path spelling it. In the graph with length-$(l-1)$ paths as vertices
and length-$l$ paths as edges, delete that one edge. For $l=1$ use
the original graph. Overlaps make the new presentation before deletion
irreducible with unchanged exponential growth. Strict Perron comparison
lowers the radius on deletion. Every avoiding word of length at least
$l$ still has a representing path there. A slightly larger positive
base, still below $\lambda$, absorbs any polynomial factors and a
constant handles short words. This counts even the finite paths that
cannot continue to avoid the word. A proper subshift omits some
admissible word, giving the last assertion.
\end{proof}

\begin{lem}[Labels and forward images]\label{labels}
For a cyclic component $D$ of $Q_t$, let $Y_{t,D}$ and $U_{t,D}$
be the output and first inserted-input shifts of its internal paths.
Read labels in spatial order, reversing scan order. Both shifts are
irreducible sofic of entropy $\log\rho(D)$ with bounded path
multiplicity, and $F^t(U_{t,D})=Y_{t,D}$.

For fixed $j\ge0$, $F^j$ is onto $\A$, is at most $b^{jw}$-to-one
and preserves entropy on every subshift. It takes irreducible sofic
shifts to irreducible sofic shifts, preserving bounded path multiplicity
in the corresponding higher-block presentation.
\end{lem}
\begin{proof}
A starting pair and an output word specify the path. Given the starting
pair and the first input letters instead, the forward rule first gives
each output, then inversion gives the other letter. This bounds either
multiplicity by the vertex count of $D$. Every finite internal path
extends both ways. Along an infinite path the overlap of consecutive
states forces the contexts to be the actual input blocks. The two
tracks are different and have the indicated common output.

Every length-$k$ image word has at most $b^{jw}$ possible input
blocks of length $k+jw$, since its right collar of $jw$ letters
determines the rest by inversion. Comparing the two word counts
gives entropy preservation. Label overlapping paths of length $jw+1$
by their recoded letters. Their overlaps preserve irreducibility, and
the old multiplicity bound increases by at most $b^{jw}$. On the
full shift arbitrary target blocks can be solved with any far-right
collar. A compact limit over growing central windows gives an antecedent
of the entire target. More than $b^{jw}$ distinct antecedents could be
distinguished on one common finite window, contradicting the block
bound.
\end{proof}

\subsection{When does an encounter have full exponential size?}
For the joint and source tests assume $\rho>0$ and put $\hstar=\log\rho$.
Let $\UU=\{U_{1,D}:D\text{ critical in }Q_1\}$, again removing repeats.
Images of families are taken member by member. A hit means equality
of two shifts, $F^j(Y)=U$ for $Y\in\YY$, $U\in\UU$.

\pdfbookmark[3]{Proposition 3.4. Input test}{read4}\begin{prop}[Input test]\label{input}
Conditions 1, 2 and 5 of Theorem~\ref{main} are equivalent to the
absence of hits for $0\le j\le T-2$. A hit in this range gives the
stated lower bound on $\err_T(J)$.
\end{prop}
\begin{proof}
\emph{Absence of hits.}
Take a one-step exceptional output on the ring. If it has several
antecedents, its word transition fixes at least two contexts. If it
has none, the transition is a total map without a fixed point and
has a cycle of length at least two. In both cases a pair survives
repetition of the word and closes after a suitable number of copies.
Thus the periodic extension of this output lies in some $Y_{1,D}$
with $D$ cyclic. For an input in $\xr$ a partner already exists on
the given ring, so its periodic extension lies in some $U_{1,D'}$.

By Lemma~\ref{defect} each word counted by $E_k$, $k<T$, therefore
extends to a point of
\[
              F^j(Y_{1,D})\cap U_{1,D'},\qquad 0\le j<k .
\]
If either component is subcritical, the corresponding presentation
has radius below $\rho$. If both are critical, absence of a hit makes
the intersection proper in at least one shift. In the latter case
apply the forbidden-word estimate of Lemma~\ref{lang}. Each indexed
word is determined by its block at sites $0,\ldots,n-1$. There are
only finitely many choices of $j,D,D'$ through the horizon. Hence
$E_k=O(\theta^n)$ for one $0<\theta<\rho$ and all $1\le k<T$.

Telescoping the statistic estimate in Lemma~\ref{defect} gives
condition 5. There are only $M^T+1$ potentially nonzero bins.
The zero bin is $G$, and summing the centered bins against $a(a-1)$
recovers $C$. This gives condition 1, which implies condition 2.
Weighting by $\phi(a)$ gives the assertion about $D_\phi$.

\emph{Presence of a hit.}
Suppose $F^j(Y_{1,D})=U_{1,D'}$ with both components critical.
Present the left side by recoding overlapping blocks of $jw+1$ edges
in $D$ and the right side by the first input labels in $D'$.
Read both in the same spatial direction. Form the fiber product
by pairing edges with the same letter, as in the common extension
of Boyle and Petersen~\cite[proof of Lemma~6.8]{bp}.
Every common bi-infinite word lifts. For a finite word the number
of product paths is bounded by the product of the two multiplicity
bounds. Each projection extends within its own presentation, so every
product path spells a word of the common shift. Comparison of path
and word counts gives product radius $\rho$.

Choose a component of this radius with period $p$. On all sufficiently
large multiples $n$ of $p$, its closed paths give at least $c_0\rho^n$
distinct marked words $u$, by the cyclic trace estimate and bounded
multiplicity. Both projections now close \emph{at width $n$}.
The first gives an output $y$ with two different ring antecedents
and $g^j(y)=u$. Hence $d_{j+1}(u)\ge2$. The second puts $u$ in
$\xr$. Thus $E_{j+1}\ge c_0\rho^n$ on those widths. Since $j+1<T$,
the lower estimate in Lemma~\ref{defect} survives the telescope.
This contradicts condition 2 and proves the quantitative assertion.
\end{proof}

Repetition served only to place a missing word in a language in the
upper bound. Using that argument for the lower bound would risk
counting antecedents on a larger ring.

\section{The orbit of the critical output shifts}\label{orbit}
A point on the infinite line can have two pasts that coincide far
to the left. In particular it need not come from a two-sided path
of distinct pairs. We use the part of the path that is forced to survive.

Write $\MM_t=\{y:\#(F^t)^{-1}(y)\ge2\}$ on the full line, a range
multiplicity set in the terminology of Boyle, Carlsen and Eilers
\cite[Def.~3.4]{bce}. We do not assume closedness of $\MM_t$.
For context, the degree theorem recalled in~\cite[Thm.~4.1]{aq}
counts fibers over doubly transitive points under its finite-to-one
shift-of-finite-type domain hypotheses, and Yoo~\cite{yoo} studies
multiplicities over invariant measures. Here we will identify an
entire shift from a one-sided recurrence property at an entropy threshold.

\begin{lem}[Spatial tail]\label{spatial}
If $F^t x=F^t x'=y$ and $x\ne x'$, sufficiently far to the spatial
right the output $y$ and the first input $x$ label a common ray in one
cyclic component $D$ of $Q_t$. This ray assertion requires no rate hypothesis. If $\rho>0$ and $y$ is right-transitive in an
irreducible sofic shift $Z$ of entropy at least $\hstar$, then
$Z=Y_{t,D}$ with $D$ critical. Under the same hypotheses, if $x$ is such a point instead,
$Z=U_{t,D}$ with $D$ critical. Conversely every point of either
component shift has the corresponding multiplicity or partner.
\end{lem}
\begin{proof}
Choose $m$ with $x_m\ne x'_m$. At each $i\ge m$ the contexts on
$[i+1,i+wt]$ must differ. Equal contexts and equal outputs would
force equality at $i,i-1,\ldots,m$. For $i>m$ the edge for $i$ goes from this
context pair to the one at $i-1$. As $i$ increases we therefore
follow the path \emph{against} the scan direction. The
component graph is acyclic after contraction, so the ray eventually
stays in a single component, cyclic by finiteness.

Every word of the indicated $Z$ occurs far enough along this ray
to belong to the corresponding component shift. Thus $Z$ is contained
in that shift. Its entropy is at least $\hstar$, while the containing
shift has entropy $\log\rho(D)\le\hstar$. Lemma~\ref{lang} forces
equality of shifts and criticality. The converse follows by reading
both tracks of an internal two-sided path.
\end{proof}

\begin{lem}[Equal images]\label{image}
For irreducible sofic shifts $X,X'$ of entropy $\hstar$, if
$X\ne X'$ and $F(X)=F(X')$, then both $X,X'$ belong to $\UU$.
For each such $X$ one has
\[
                     F(X)\in\YY\quad\Longleftrightarrow\quad X\in\UU .
\]
\end{lem}
\begin{proof}
A right-transitive $x$ in $X$ cannot lie in $X'$. Otherwise
$X\subseteq X'$ and entropy forces equality. The common image
supplies a partner in $X'$, so Lemma~\ref{spatial} gives $X\in\UU$.
Choose a right-transitive point separately in $X'$ for the reverse
role. For the equivalence, if $F(X)\in\YY$ then every $x\in X$ has
a partner in the full shift. Apply the same lemma to a right-transitive
$x$. The converse is the label identity in Lemma~\ref{labels}.
\end{proof}

\begin{prop}[The two unions]\label{union}
At every positive depth, without an additivity assumption,
\[
 \MM_t=\bigcup_{j=0}^{t-1}F^j(\MM_1),\qquad
 \YY_t=\bigcup_{j=0}^{t-1}F^j(\YY).
\]
The first union consists of points, the second of shifts.
\end{prop}
\begin{proof}
Two distinct pasts first meet at some time $k\le t$. Their common
value then belongs to $\MM_1$ and has $j=t-k$ steps to go.
Conversely extend the two pasts of a member of $\MM_1$ backwards
$t-j-1$ more steps by surjectivity. This proves the point identity.

For $Y\in\YY$ and $j<t$, the shift $F^j(Y)$ has entropy $\hstar$
and lies inside $\MM_t$. Apply Lemma~\ref{spatial} to a right-transitive
point to obtain one inclusion of families. Conversely choose a
right-transitive $z$ in $Z\in\YY_t$. Write $z=F^j(y)$ with $y\in\MM_1$
by the point identity. The right tail of $y$ comes from a cyclic
component $D$ of $Q_1$. For each word of $Z$ choose an occurrence
so far to the right in $z$ that the input block in $y$, including
its entire $jw$-letter right collar, lies on this tail. That path
extends inside $D$. Thus $Z\subseteq F^j(Y_{1,D})$. Entropy comparison
again gives criticality and equality. The argument needs no recurrence
of $y$ itself.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]\label{return}\leavevmode\pdfbookmark[2]{Completion of the proof of Theorem 1.2}{read5}%
By Lemma~\ref{image}, the hits in Proposition~\ref{input} correspond
exactly to positive returns at times $1,\ldots,T-1$. In their absence
$F$ is injective on the collection of shifts in generations $0$ through
$T-2$. Indeed equality of the images of two distinct members would
put both in $\UU$. Given $F^a(Y)=F^b(Y')$ with $0\le b\le a<T$,
cancel $b$ times. If $a>b$ this gives a forbidden return, and if
$a=b$ it gives $Y=Y'$. Thus each generation has $s$ members and the
generations are pairwise disjoint as families. Conversely this
separation excludes a return.

Proposition~\ref{union} bounds the cardinality by $Ts$, with equality
exactly for those separated generations of full size. This proves
the remaining equivalences. In particular joint additivity at $T$
is equivalent to joint additivity at every depth through $T$.
\end{proof}

\paragraph{Finite comparison at fixed depth.}\label{decision}
Given finite irreducible presentations, compare their languages by
starting both subset machines at all vertices and declaring every
nonempty subset accepting. A reachable pair with just one empty
subset witnesses inequality. If no such pair is reachable the languages
agree. The search uses at most $2^{v+v'}$ pairs for vertex counts
$v,v'$. One may compare the recoded generations to the seed family,
or remove duplicate languages at depth $T$ and at depth one.
The formal treatment uses choice in selecting presentations. This
finite comparison supplies neither a verified uniform extraction
procedure nor a stopping rule for all depths at once.

For Example~\ref{tiny}, the inverse update is $r\mapsto y+r$ modulo
three. Each of the two nonzero ordered differences gives one strongly
connected component of radius three. Both present the full shift.
Thus $s=1$ although $c_1=2$. The full shift maps onto itself. The return at time one violates condition 3
at $T=2$. This conclusion uses the
language calculation, independently of the two small rings.

\section{When a finite word determines the past}\label{sources}
Fix an irreducible sofic source shift $Z$ of entropy $h\ge\hstar$.
For a cut $m\in\ZZ$, let $S_{t,m}$ be the least $k\ge1$ for which
the word $z_m\cdots z_{m+k-1}$, scanned from the right, resets all
depth-$t$ contexts. Set it to infinity if there is no such $k$.
A reset persists under extension on either side, since the word acts
as a constant map and the symbol maps are total.

\pdfbookmark[2]{Proposition 5.1. A source test}{read6}\begin{prop}[A source test]\label{reset}
These three conditions are equivalent.
\begin{enumerate}
\item $Z\in\YY_t$.
\item No nonempty admissible word of $Z$ resets the depth-$t$ scan.
\item Every point of $Z$ has at least two full-line antecedents at depth $t$.
\end{enumerate}
\end{prop}
\begin{proof}
In the first case each word occurs along an internal path of distinct
pairs. In the second, fix $z\in Z$ and take a surviving pair path on
each growing central block. Use the whole pair graph, including
transient vertices. Finitely many choices on each finite interval
allow a diagonal subsequence giving a two-sided path over $z$.
Overlaps recover two antecedents, different since every context pair
is off the diagonal. In the third case apply Lemma~\ref{spatial}
to a right-transitive point of $Z$.
\end{proof}

Suppose a probability law supported on $Z$ satisfies, at the cut in
question, the cylinder estimate
\begin{equation}\label{cut}
 \Prb\{z_m\cdots z_{m+k-1}=u\}\le \kappa_m e^{-kh}
 \quad(k\ge1,\ |u|=k),\qquad \kappa_m<\infty.
\end{equation}
We may increase $\kappa_m$ to at least one. This does not require independent
letters or stationarity.

\begin{prop}[Synchronization outside the family]\label{source}
If $Z\notin\YY_t$ and \eqref{cut} holds at $m$, then for some
$C<\infty$ and $0<\theta<e^h$,
\[
 \Prb\{S_{t,m}>k\}\le C \kappa_m(\theta e^{-h})^k\qquad(k\ge0).
\]
In particular $S_{t,m}$ has a finite positive exponential moment.
\end{prop}
\begin{proof}
Proposition~\ref{reset} supplies a reset word. A failing block must
avoid it. Multiply the finite word bound from Lemma~\ref{lang} by
\eqref{cut}, increasing $C$ for $k=0$. The tail bound is summable
even after weighting by $e^{\alpha k}$ for $0<\alpha<h-\log\theta$.
\end{proof}

Occurrence of a synchronizing word is also central to the exponential
estimate for exact finite-state sources of Travers and Crutchfield
\cite[Thm.~1]{tc}. In the present setting the source generating the
letters can be separate from the machine being reset. We only use
an upper bound on the failure probability.

\begin{lem}[A law satisfying the cut estimate]\label{law}
For this lemma $Z$ may be any irreducible sofic shift of entropy $h$. Take an irreducible presentation of $Z$ with path multiplicity at most
$B$, radius $\lambda=e^h$ and positive left and right Perron vectors
$\ell,r$ with $\ell^{\!T}r=1$. Suppose a stationary Parry edge process
is given~\cite{parry}. The vertex mass at $i$ is $\ell_i r_i$, and
each particular edge $i\to j$ has conditional probability
$r_j/(\lambda r_i)$ given the current vertex and past.
The label law obeys \eqref{cut} at every cut and has entropy rate $h$.
\end{lem}
\begin{proof}
The right eigenvector equation normalizes the transitions. The left
one gives the stated stationary masses. A path of length $k$ from
$i$ to $j$ has probability $\ell_i r_j\lambda^{-k}$ by cancellation.
Summing over paths gives $\kappa_m=B\max_i\ell_i\max_j r_j$ at every cut.
Path block entropy is $k\log\lambda+O(1)$ by the same formula, and
passing to labels loses at most $\log B$ per block. The calculation
allows parallel edges and periodic components. Reversing a block
together with its labels preserves the bound.
\end{proof}

\begin{cor}[Age of a source]\label{age}
Suppose joint additivity holds at every fixed positive depth.
Choose $Y\in\YY$, $j\ge0$ and $Z=F^j(Y)$. For $1\le t\le j$,
the synchronization tail is exponentially bounded at every cut
satisfying \eqref{cut}. If the law satisfies \eqref{cut} at all cuts,
almost surely there is exactly one full-line antecedent at each of
these depths. For $t\ge j+1$, every point has several antecedents and
no admissible word resets.
\end{cor}
\begin{proof}
Each positive return time $a$ is ruled out by applying
Theorem~\ref{main} at $a+1$. The disjoint generations and
Proposition~\ref{union} give $Z\in\YY_t$ exactly for $t\ge j+1$.
This proves the late assertion by Proposition~\ref{reset}.
At earlier depths apply Proposition~\ref{source}. Intersect the
probability-one events of eventual reset over all integer cuts
and the finitely many early depths. At each cut any two antecedents
must agree on the recovered boundary starting there, hence on its
first letter. Existence follows from surjectivity. For $j=0$ the
early range is empty.
\end{proof}

\begin{ex}[A common point at two different ages]\label{agedexample}\leavevmode\pdfbookmark[2]{Example 5.5. A common point at two different ages}{read7}%
On $\{0,1,2\}$ take the following rule. Rows specify the right letter
and columns the letter being updated.
\[
\begin{array}{c|ccc}
 f(x,r)&x=0&x=1&x=2\\ \hline
 r=0&2&1&0\\
 r=1&1&2&0\\
 r=2&2&1&0
\end{array}
\]
Output zero sends every context to $2$. On contexts $0,1$ the
inverse symbols $1,2$ respectively swap and fix the contexts.
After one surviving step the pair must be $(0,1)$ or $(1,0)$.
The only cyclic component therefore has adjacency all ones, radius
two, output shift $Y=\{1,2\}^{\ZZ}$ and input shift $U=\{0,1\}^{\ZZ}$.
Write $\bar a$ for a constant point. We have $F(\bar1)=\bar2$,
$F(\bar2)=\bar0$ and $F(\bar0)=\bar2$. Thus every $F^j(Y)$ contains
$\bar2$, using $\bar2$ at even $j$ and $\bar1$ at odd $j$ as starting
points. None equals $U$. Proposition~\ref{input} gives joint
additivity at every fixed depth.

Yet $\bar2\in Y\cap F(Y)$ has two one-step antecedents. Even at age
one, early uniqueness can only be asserted almost surely under the
stated bounds. On the separate source $U$ with the fair product law,
the only failing block at depth one is a string of ones, with
probability $2^{-k}$. Adding an atom at $\bar1$ preserves full
support on $U$ but violates \eqref{cut} and leaves a positive failure
probability at every length.
\end{ex}

The same rule explains the direction in Lemma~\ref{spatial}.
Take $z$ in $\{0,2\}^{\ZZ}$ with every word on those two symbols
occurring arbitrarily far to the left, $z_{-1}=0$ and $z_i=2$ for
$i\ge0$. The constant right tails of zeros and ones give two possible
inputs on $i\ge0$. Both inputs are forced to $2$ at $-1$ and agree
thereafter to the left. Thus left recurrence and ambiguity together
would wrongly identify $\{0,2\}^{\ZZ}$ as the critical output shift.

\section{Why the collision comparison alone is insufficient}\label{failure}
We give a fixed-horizon example whose long-width conclusions use only
finite support checks and Perron theory. It also introduces a useful
second way to perform a two-step inverse scan.

On $\ZZ/4\ZZ$ let $h(0),h(1),h(2),h(3)$ be $0,1,3,2$ respectively,
and set
\[
 f(x,r)=x-h(r),\qquad T_y(r)=y+h(r).
\]
Each $T_y$ is a permutation. For two steps keep the right letter $a$
in the intermediate configuration and $b'$ in the initial configuration.
Reading $y$ updates the pair of letters by
\[
           (a,b')\longmapsto (u,T_u(b')),\qquad u=T_y(a).
\]
These states will be called stacks. The update is bijective for each
$y$. As for a one-row scan, closed stack paths represent antecedents. The first row reconstructs a periodic intermediate word and the second
a periodic input. Conversely the input specifies its intermediate
word. This description includes widths one and two.

For an ordered pair of different stacks, the first row in which they
differ stays fixed. Within each such class every symbol acts by a
permutation. Consider also the walk on the $24$ permutations $\sigma$
given by $\sigma\mapsto T_y\circ\sigma$. The table records an exponent
$e$ at which every entry of the corresponding adjacency power is
positive.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
State space & Size & $e$\\
\midrule
Permutations of four letters &24&3\\
Ordered unequal contexts, one row &12&3\\
Two stacks, first difference in row 1 &192&7\\
Two stacks, first difference in row 2 &48&4\\
\bottomrule
\end{tabular}
\end{center}
For an exact check, write $T'_y$ for the indicated transition on the
state space $V$. Start with $R_0(v)=\{v\}$ and simultaneously replace
each set by
\[
                R_{l+1}(v)=\bigcup_{y=0}^3 R_l(T'_y v).
\]
The table tests $R_e(v)=V$ for every $v$. This finite calculation is
separate from the general theorems. The rule was selected by a search
over small permutation tables. No minimality is claimed.

Each block is primitive and has row and column sums four. By marked
traces $C_1/N\to1$ and $C_2/N\to2$, where $N=4^n$ and $\rho=4$.
The random permutation from a uniform output word tends in law to
uniform on the $24$ states by the same primitivity and double
stochasticity after normalization. Nine permutations have no fixed
point, so $G_1/N\to3/8$. Applying the image-size bound
of Defant and Propp~\cite[Lemma~2]{dpmap} to $g^2$ amounts to
Cauchy--Schwarz in the form
\[
 N^2=\Bigl(\sum_u d_2(u)\Bigr)^2
 \le (N-G_2)\sum_u d_2(u)^2=(N-G_2)(N+C_2).
\]
It follows that $\limsup G_2/N\le2/3$ and
$\liminf(2G_1-G_2)/N\ge1/12$. The collision comparison holds at
two steps while the deficit comparison fails.

\section{Comparing scans at different depths}\label{transfer}

A trace counts closed paths. On a long finite stretch of output there
is no reason to finish at the initial pair. A surviving path can spend
time in several critical components, and each change of component can
increase the power of the length that appears in the path count.
We now develop a way to compare those changes across depths.

\subsection{A boundary and a stack}

Call the scan of Lemma~\ref{scan} the \emph{literal scan}. Its single
state is a word of length $d=wt$. In the \emph{stack scan}, a single
state has $t$ rows of length $w$, numbered from the output down towards
the input. Pass the output letter to row 1, solve one step and pass
the inserted letter to row 2, continuing to the bottom. Each row
updates its own context.

The stack is the statewise inverse of a product of letter-to-letter
transducers. For the product, inversion and forward memory bound see
Bleak, Cameron and Olukoya~\cite[pp.~9--11, Props.~3.2 and~3.8]{bco}.
Each forward row forgets its initial context after $w$ input letters,
so $wt$ input letters determine the forward stack state. A block of
$wt$ \emph{output} letters need not reset the inverse scan.

Write $K_t$ for the resulting ordered pair
graph, again discarding an edge when the two full states agree.
A common prefix of rows remains common. Thus the first differing
row $i$ can only increase along a path. We call
\[
                         j=t-i+1
\]
the layer of the pair. A pair differing in the top row is in layer
$t$. The distinction between row and layer will matter when we
delete rows.

Recall the shortened words $p_j(v)$ of Proposition~\ref{layer}. Let
$R(v)$ be the stack of the first $w$ letters of each of
$p_{t-1}(v),p_{t-2}(v),\ldots,p_0(v)$, in that order. For example,
at depth two and span one, $R(xr)=(f(x,r),x)$. Two different
boundaries can give the same stack if the rule ignores $r$.
For a function $u$ on distinct stack pairs, extend it by zero on
equal pairs and put
\[
                  (\Pi u)(v,v')=u(R(v),R(v')),\qquad v\ne v'.
\]
All vector spaces in the spectral arguments are complex.

\begin{prop}[Delayed comparison]\label{delay}
For each positive depth,
\[
 Q_t\Pi=\Pi K_t,\qquad K_t^d\ker\Pi=0,\qquad
             \operatorname{im}Q_t^d\subseteq\operatorname{im}\Pi .
\]
The nonzero Jordan structures of $Q_t$ and $K_t$ agree. Their cyclic
components correspond, preserving reachability, layers, periods and
internal nonzero spectra with algebraic multiplicities.
\end{prop}

The matrix conclusion is familiar from the theory of shift
equivalence. See Boyle and Schmieding~\cite[\S2.4, especially the
discussion following Cor.~2.4.5]{bs} on the nonsingular part.
We give a direct proof. The correspondence of components needs
information about individual paths.

\begin{proof}
\emph{One update and the delay.}
Prepend the letter recovered by the literal scan to the old boundary.
Applying the local rule successively to this extended word gives,
at each stage, a leading letter followed by the old shortened word.
The first $w$ letters of the latter are exactly the context needed to
recover the leading letter from the stage above. Uniqueness down the
stack now gives the same bottom letter and the new stack $R$ of the
updated boundary. Summing over symbols yields the intertwining, since
a pair that has merged can never separate.

For a word of $d$ successive symbols, the final literal state consists
of the $d$ bottom insertions, latest first. It therefore depends only
on the original stack and the symbols. Conversely, start from an
\emph{arbitrary} stack. The $d$ bottom insertions in spatial order
determine $d-w$ insertions one level higher by applying $f$ to all
windows wholly inside that word. The omitted right end is just where
the old context could be needed. Repeating this argument gives
$d-jw$ letters $j$ levels above the bottom, down to $w$ letters in
the top row. Taking the first $w$ at each level shows that the final
stack is $R$ of the bottom word.

\emph{Matrix consequences.}
A function in $\ker\Pi$ vanishes on distinct pairs of stacks in the
image of $R$. After $d$ updates every surviving pair is of this form,
giving the kernel assertion. For any function on literal pairs,
sum its values on the two final bottom words over all length-$d$
symbol sequences, evaluating equal pairs as zero. This is a function
of the two starting stacks and vanishes when they coincide. Pulling
it back gives $Q_t^d$ applied to the original function. This proves
the range inclusion, including paths killed before the last letter.

For $\lambda\ne0$, $K_t$ is invertible on its generalized
$\lambda$-eigenspace, so $\Pi$ is injective there. Every generalized
$\lambda$-vector of $Q_t$ lies in $\operatorname{im}Q_t^d$ and
therefore has a preimage under $\Pi$. Decompose that preimage into
primary components. Intertwining sends each summand to its matching
primary space or to zero. The $\lambda$ summand suffices. The induced
isomorphism intertwines the restrictions.

\emph{Components.}
On a literal closed walk the projected states cannot merge, since a
further $d$ steps would then merge the literal states. In the other
direction, repeat a closed stack walk periodically and at every cut
read the preceding $d$ bottom insertions on each track, latest first.
The delay argument gives literal states projecting to the prescribed
stack states. The one-step calculation gives the required transitions.
The literal states are distinct and forced. This is a bijection of
marked closed walks of each length, even for lengths below $d$.

A literal path between cyclic vertices projects without merging because
its final projection is distinct. Conversely choose literal cyclic
vertices whose projections are joined by a stack path. Follow the
stack labels from the literal source, then run sufficiently many
circuits of the projected target cycle to take at least $d$ further
steps and end in the designated phase. The literal endpoint is now the
chosen target by overwrite. A merger anywhere would have prevented
the distinct final projection. This proves the reachability equivalence
on cyclic vertices. Every stack cycle has a literal lift, so mutual
reachability gives a bijection on cyclic components.

On a closed walk the first differing row is constant. In row $i$ the
two contexts come from the fields after $t-i$ forward updates of the
bottom inputs. Equality in that row at every cut is precisely equality
of those fields. Thus the inputs first meet at $t-i+1$, as required
for the literal layer. Corresponding components have identical
internal traces at every positive power by the marked bijection.
The gcd of the positive return lengths and the power-sum argument of
Proposition~\ref{layer} give the period and spectrum claims.
\end{proof}

\subsection{Which components lift?}

A \emph{lift} here is a morphism $\pi:E\to B$ of finite directed
multigraphs that is onto on vertices and gives a bijection on the
outgoing edges at each vertex. This is the right-covering condition
of Jung and Lee~\cite[\S2]{jl}. Parallel edges are distinguished.
We write $D\leadsto D'$ if there is a directed path from a vertex
of $D$ to a vertex of $D'$. Inside the inverse image of a component
$D$, retain only edges over internal edges of $D$. A terminal
component has no exit in this restricted graph. For related
surjectivity of terminal components see MacDonald~\cite[Rem.~5.4]{mac}.

\begin{lem}[Critical lifts]\label{lift}
Let $\pi:E\to B$ be a lift and $\rho(B)>0$. The two radii agree.
Above each critical component $D$ of $B$ the critical components of
$E$ are precisely the terminal components of its restricted preimage.
Each projects onto $D$ and is closed under lifts of all internal
edges. There are no other critical components of $E$.

Distinct critical lifts of the same $D$ cannot reach one another.
For distinct critical $D,D'$, one has
\[
 D\leadsto D'
 \quad\Longleftrightarrow\quad
 \text{every critical lift of $D$ reaches some critical lift of $D'$.}
\]
\end{lem}
\begin{proof}
A path has exactly as many lifts as there are preimages of its first
vertex. Comparing path counts gives equal radii. A component projects
inside one component, and the same count for internal paths excludes
critical components over a subcritical one. A path leaving $D$ cannot
return, so the components of the restricted preimage are also components
of $E$.

Pull back a strictly positive right Perron vector of $D$ to a vector
$v$ on this preimage. The outgoing bijections give the eigenvector
equation there. For a component $C$ of the preimage, with internal
adjacency $A_C$, we have
$A_C v_C\le \rho(B)v_C$. An exit over an internal edge makes at least
one inequality strict. Multiplication by a positive left Perron vector
of $A_C$ then gives $\rho(C)<\rho(B)$. For a terminal component
equality holds, giving criticality. There is at least one terminal
component since the preimage is finite and nonempty. Lifting internal
paths from any of its vertices proves surjectivity onto $D$. Terminality
and the impossibility of leaving and returning to $D$ prove the
nonreachability assertion.

Now choose any critical lift of $D$. Lift a base path to $D'$ from
a vertex in the chosen component above its start. Once above $D'$,
follow internal edges to a terminal component of its preimage.
This gives the required target. Projecting any such path proves the
converse.
\end{proof}

Three small lifts explain the qualifications. Over a single loop the
map on two vertices $0\mapsto1,\ 1\mapsto1$ has a transient vertex
reaching the critical loop. With the swap $0\leftrightarrow1$ the
unique critical lift has period two. Finally, take two disjoint
copies of a graph consisting of two looped vertices with one bridge
from the first to the second. Each lifted source reaches only the
target in its own copy. The target may depend on the source.

\subsection{Intervals of rows}

\begin{prop}[Intervals and divisibility]\label{convex}
In $K_t$ take the induced graph of pairs whose first difference lies
in $[i,i+r-1]\subseteq[1,t]$. Retaining exactly these rows gives a
lift onto $K_r$. For each $j\ge1$, in $\mathbb Z[x]$,
\[
              H_j\mid H_{j+1},\qquad P_j^2\mid P_{j-1}P_{j+1}.
\]
For each nonzero complex number its algebraic multiplicity in $P_t$
is discretely convex as a function of $t$.

When $\rho>0$, let $c_j$ count critical components in layer $j$ at
depth $j$. At every depth $t\ge j$ that layer has exactly $c_j$
critical components, in either scan, and $1\le c_j\le c_{j+1}$.
\end{prop}
\begin{proof}
Each retained vertex has $M^{i-1}$ choices for the common prefix and
$M^{2(t-i-r+1)}$ choices for the two lower tails. At a fixed lifted
vertex each common row above $i$ sends its incoming symbol to its
recovered letter by a permutation. Their composition bijects the
top symbols with the symbols entering row $i$. An edge downstairs
therefore lifts uniquely. Agreement of the retained blocks after a
step means exactly that the pair either merges or leaves the interval.
The top symbol of the lifted edge may differ from the one downstairs.

Apply the same argument to the subgraph of $K_{j+1}$ with first
difference in row 1, forgetting the bottom row and retaining first
difference in row 1 downstairs. Whether an edge remains in that
subgraph depends only on the retained top row. Pullback of functions
is an injective intertwiner, so the characteristic polynomial downstairs
divides the one upstairs by restriction to an invariant subspace.
By Proposition~\ref{delay}, the cyclic components of either layer have
the same nonzero spectra as in the literal scan. All other components
contribute only zero roots. Proposition~\ref{layer} now gives
$H_j\mid H_{j+1}$, with integral quotient by monic division. Since
$P_j/P_{j-1}=H_j$, the second divisibility and convexity follow.

At positive radius the multiplicity of $\rho$ in $H_j$ counts exactly
the critical components of layer $j$. Each such component contributes
one simple Perron root. Proposition~\ref{layer} gives independence
of the ambient depth, and divisibility gives monotonicity starting
with $c_1\ge1$.
\end{proof}

\subsection{Height and the duration of ambiguity}

For $\rho>0$ let $h_t$ be the size of the largest Jordan block of
$Q_t$ at $\rho$ and put $h_0=0$. A critical chain counts the distinct
critical components visited by a directed path. There may be
subcritical components between visits.

\pdfbookmark[3]{Proposition 7.4. Height on an interval}{read8}\begin{prop}[Height on an interval]\label{height}
The maximum number of critical visits in $Q_t$ or $K_t$ is $h_t$.
In $K_t$ the maximum number in any specified interval of $r$ first
differing rows equals $h_r$. Consequently
\[
 \max(h_s,h_t)\le h_{s+t}\le h_s+h_t,\qquad
 \gamma=\lim_{t\to\infty}\frac{h_t}{t}
             =\inf_{t\ge1}\frac{h_t}{t}.
\]
At fixed depth $t\ge1$ the probability that $k$ independent uniform
symbols fail to reset the scan is
$\Theta_t(k^{h_t-1}(\rho/b)^k)$ as $k\to\infty$.
If $\rho=b$ then $h_t=1$ at every positive depth.
\end{prop}
\begin{proof}
We use Rothblum's index theorem~\cite{roth}, as stated by
Schneider~\cite[\S4, before Thm.~4.4]{sch}. We give a direct proof
that also yields the probability estimate.

Let $A$ be a nonnegative integer adjacency matrix of radius $\rho>0$
and $h$ the maximum critical count. The total number of paths of
length $k$ is $\Theta(k^{h-1}\rho^k)$. This fixed-graph estimate
also follows from Chistikov, Kiefer, Murawski and
Purser~\cite[Def.~7.7 and Lemma~7.9]{ckmp}. Add a new source with
one edge to each original vertex and a new sink with one edge from
each original vertex. The total is now a single entry of the enlarged matrix
raised to the power $k+2$. A path visiting $h$ critical components
can spend any remaining steps in the last one before taking the
edge to the sink. Thus the degree pair in their estimate is
$(\rho,h-1)$ at every sufficiently large length.

Here is the direct count. Fix a route in the finite
acyclic graph of components and fix the crossing edges. A stay of
length $\ell$ in a critical component has $O(\rho^\ell)$ possibilities
by a positive Perron vector. For subcritical components use a common
base in $(0,\rho)$ above all their radii. For a route with $a\ge1$
critical stays, fixing the subcritical lengths leaves
$O((1+k)^{a-1})$ allocations of the remaining length. Sum over the
subcritical lengths using geometric series after division by $\rho^k$.
Routes with no critical stay are exponentially smaller, even allowing
for the polynomial number of allocations.

For the lower bound fix a route with $h$ critical visits and fix
joining paths. In each of the first $h-1$ critical components insert
returns at one designated vertex, choosing independently sufficiently
large multiples of a common period up to $k/(2h)$. At each allowed
length $\ell$ there are at least a constant times $\rho^\ell$
returns by periodic Perron theory. Spend the remaining steps in
the last component, with arbitrary endpoint. The positive right
Perron vector bounds the number of these continuations below by a
constant times $\rho$ to the remaining power, at every length.
The exit times distinguish the allocations. This gives the claim
also when $h=1$.

The generating function $\ind^{\!T}(I-zA)^{-1}\ind$ consequently
grows as $\Theta((1-\rho z)^{-h})$ for real $z$ increasing to
$1/\rho$, by summing the polynomial times the geometric series.
The resolvent therefore needs a block of size at least $h$ at $\rho$.
A larger peripheral block would contradict the same path upper
bound on the norm of $A^k$ by the Jordan power formula. This proves
the index assertion. Apply it to both scans using
Proposition~\ref{delay}.

The induced interval in Proposition~\ref{convex} has radius $\rho$
by Lemma~\ref{lift}. No path can leave the interval and return, so
its components and their criticality agree with those in the full
graph. The critical visits on any path in the interval project to
distinct critical visits by Lemma~\ref{lift}. Conversely lift a
critical chain one link at a time, each time starting at the
component just attained and joining inside it. This proves interval
exactness. Splitting the rows into two consecutive intervals gives
the inequalities, and subadditivity gives the limit.

Finally apply Proposition~\ref{trace} to compare nonreset words
with paths and divide by $b^k$. At $\rho=b$ the probability bound
forces $h_t=1$.
\end{proof}

\section{What can be learned from sampled times?}\label{samples}

Assume $\rho>0$. Section~\ref{failure} showed how the collision
comparison can hold even when the deficit comparison fails. We first
identify exactly what that single comparison controls. We then ask
what happens if one observation step represents several updates of
the automaton.

\subsection{A test with periods}

\pdfbookmark[3]{Proposition 8.1. Collision additivity}{read9}\begin{prop}[Collision additivity]\label{uniform}
Fix $T\ge1$. Then $C_T-TC_1=o(\rho^n)$ over all widths if and only
if in each layer through $T$, projection of a stack pair to its
first differing row gives exactly one critical lift of every one-step
critical component, with the same period. In this case for some
$0<\theta<\rho$,
\[
                   C_r-rC_1=O(\theta^n)\qquad(1\le r\le T).
\]
Here layer $j$ can be tested in $K_j$, or in any $K_t$ with $t\ge j$.
\end{prop}
\begin{proof}
For each peripheral value $\lambda$, meaning $|\lambda|=\rho$,
write $m_j(\lambda)$ for its multiplicity in $H_j$, using zero for
absence. Only finitely many values occur through $T$. A trace weights
each eigenvalue by its algebraic multiplicity even for a nontrivial
Jordan block. Thus
\[
 \frac{C_T-TC_1}{\rho^n}
 =\sum_{|\lambda|=\rho}
 \left(\sum_{j=1}^T (m_j(\lambda)-m_1(\lambda))\right)
           (\lambda/\rho)^n + O((\theta/\rho)^n),
\]
taking $\theta$ strictly between the maximum subperipheral modulus
and $\rho$, or any number in $(0,\rho)$ if there is none.
If the left side tends to zero, multiply by
$(\overline{\lambda_0}/\rho)^n$ for one chosen value and average
over $n=1,\ldots,N'$ as $N'\to\infty$. Every other phase has mean
zero by the geometric sum formula. Thus the coefficient of each
phase vanishes. By Proposition~\ref{convex} all differences in its
sum are nonnegative, so each layer has exactly the one-step
peripheral multiset.

In particular $c_j=c_1$. The single-row lift of
Proposition~\ref{convex} and Lemma~\ref{lift} give at least one
critical lift per base component, hence exactly one. Every lifted
period is a multiple of its base period by projection of closed
walks. An irreducible critical component of period $p$ contributes
the $p$ simple peripheral roots $\rho\exp(2\pi i l/p)$ for
$0\le l<p$. The sum of the periods is unchanged, so each period
agrees. This works at every compatible ambient depth.

Conversely one lift per component with the matching period gives
the same peripheral multiset in every layer. The trace expansion
through any $r\le T$ then gives the stated errors.
\end{proof}

For unrestricted spectra, one period-two component and two
period-one components at the same radius give the same leading
trace on even widths. In the comparison above, divisibility makes
each coefficient of the excess nonnegative. On common multiples of
all periods the phases are one, so no excess can cancel there.
The phase argument applies directly to the stated all-width limit.

\subsection{The coarse and fine comparisons}

Fix integers $p\ge1$, $k\ge2$ and $T=pk$. The comparisons now use
time $p$ as the baseline. Two monotone sequences do the work, one
for each statistic.

\begin{lem}[Sampling identity]\label{identity}
For real $x_1,\ldots,x_T$ and $S_j=\sum_{l=1}^j x_l$,
\[
 S_T-kS_p=\sum_{i=1}^{T-1}\min\{(k-1)i,T-i\}(x_{i+1}-x_i).
\]
For nondecreasing data the difference is at least $x_T-x_1$.
\end{lem}
\begin{proof}
Write each $x_l$ as $x_1$ plus the increments at indices below $l$.
The constant cancels. The coefficient at $i$ is
$T-i-k\max(p-i,0)$, the displayed minimum. Each coefficient is
at least one.
\end{proof}

\begin{prop}[Sampled deficit]\label{powerG}
For any finite endomap put $D_G=kG_p-G_T$. Then
\[
             D_G\ge0,\qquad
             0\le rG_1-G_r\le(r-1)D_G\qquad(1\le r\le T).
\]
For a sequence of such maps a little-oh error in the sampled
comparison implies little-oh errors through $T$ on the same positive
scale.
\end{prop}
\begin{proof}
Let $I_j$ be the image after $j$ iterations and put
$a_j=G_j-G_{j-1}=|I_{j-1}\setminus I_j|$. Every point of
$I_j\setminus I_{j+1}$ has a predecessor in $I_{j-1}$, necessarily
outside $I_j$. Distinct targets have disjoint predecessor sets.
Hence $a_j$ is nonincreasing. Equivalently, on linearizing the map
by $e_x\mapsto e_{g(x)}$, its $j$th power has rank $|I_j|$ and
nullity $G_j$. The increments are the classical Weyr numbers at zero,
counting blocks of size at least $j$~\cite[Def.~3.6]{de}.

Apply Lemma~\ref{identity} to $x_j=-a_j$. It gives
$D_G\ge a_1-a_T\ge0$. In the sum
$rG_1-G_r=\sum_{j=1}^r(a_1-a_j)$ the first term vanishes and the
others are between zero and $D_G$.
\end{proof}

\begin{prop}[Sampled collisions]\label{powerC}
For the ring maps, if $C_T-kC_p=o(\rho^n)$ then for some
$0<\theta<\rho$ one has $C_r-rC_1=O(\theta^n)$ for $1\le r\le T$.
\end{prop}
\begin{proof}
Use $x_j=m_j(\lambda)$ separately at each peripheral value.
These are nondecreasing by Proposition~\ref{convex}. In the normalized
trace expansion of Proposition~\ref{uniform}, the coefficient of
$(\lambda/\rho)^n$ for this comparison is $S_T-kS_p$. The same
phase average makes it zero. Lemma~\ref{identity} gives
$m_T(\lambda)=m_1(\lambda)$ and hence equality throughout. Only
subperipheral terms remain in every fine comparison.
\end{proof}

For clarity, $C_j$ itself need not be convex in $j$ at a given
width. For $f(x,r)=x+r$ modulo two at width one, the map is
constant and $(C_0,C_1,C_2)=(0,2,2)$.

\begin{cor}[Sampled fiber counts]\label{powerBins}
If both $C_T-kC_p$ and $G_T-kG_p$ are $o(\rho^n)$ then every
centered bin has exponentially smaller additivity error through $T$
relative to time one, with one base $\theta<\rho$, $\theta>0$.
The same holds for every fixed $D_\phi$ with a constant depending
on $\phi$.
\end{cor}
\begin{proof}
Apply Propositions~\ref{powerG} and~\ref{powerC} at $r=T$, and then
Theorem~\ref{main}. The last step uses both statistics.
\end{proof}

\begin{cor}[Changing the unit of time]\label{powers}
For each fixed $p\ge1$, collision additivity at every fixed depth is
equivalent for $F$ and $F^p$. The statement holds separately for
deficit additivity and for joint additivity. In each case the
corresponding sampled comparisons at $p,pk$ for an unbounded set
of fixed integers $k$ suffice.
\end{cor}
\begin{proof}
The rule $F^p$ has declared span $pw$, is left-permutive and has
the same radius by Proposition~\ref{radius}. For either statistic
$V$, the coarse error is
\[
               V_{pk}-kV_p=(V_{pk}-pkV_1)-k(V_p-pV_1).
\]
This gives the forward implication. Conversely, for any requested
fine depth $r$ choose one fixed $k\ge2$ in the given set with
$pk\ge r$. Use the corresponding sampled proposition, or both.
This choice precedes the width limit.
\end{proof}

\section{Critical chains as weighted walks}\label{stable}

Keep $\rho>0$. Along a path in $K_t$ the row of first difference
increases weakly, so the cost of moving from row $i$ to row $i+g$
is a displacement $g\ge0$. This is the number of rows crossed.
A connecting path itself can have arbitrarily many edges. The
advantage of displacement is that a finite list of costs will
suffice once the component counts stabilize.

\subsection{One critical component per layer}

\begin{prop}[The gap law]\label{gap}
Assume there is exactly one critical component in each layer at
every depth up to a fixed horizon, or at all depths. Within this
range, attainable positive gaps between critical components are
independent of position wherever they fit, and add whenever the
sum fits. If $d$ is the least such gap then
\[
                   h_t=1+\left\lfloor\frac{t-1}{d}\right\rfloor
\]
throughout the range. In the absence of a positive gap there,
$h_t=1$ throughout the range.
\end{prop}
\begin{proof}
A path from row $i$ to row $i+g$ remains in that interval.
Project by Proposition~\ref{convex} to $K_{g+1}$. The endpoints
are critical in the interval by Proposition~\ref{height} and project
to the first and last critical components there by Lemma~\ref{lift}.
Conversely a connection in $K_{g+1}$ lifts to any such interval.
Uniqueness fixes both endpoints. Two successive connections can be
joined within their common critical component, proving addition.
A path with $v$ critical visits needs at least $(v-1)d$ rows of
displacement, since it cannot visit two distinct critical components
at the same row. Placing successive links of gap $d$ starting at
row 1 attains the bound. Without any link only one visit is possible.
\end{proof}

\begin{cor}[One type from collisions]\label{single}
If $Q_1$ has just one critical component and collision additivity
holds at every fixed depth, the gap law holds at all depths,
including the possibility of no positive link.
\end{cor}
\begin{proof}
Apply Proposition~\ref{uniform} at each horizon, then
Proposition~\ref{gap}.
\end{proof}

\subsection{Stable layers and their types}

Assume now that the numbers $c_j$ are bounded over all $j\ge1$.
By Proposition~\ref{convex} they stabilize. Choose $L\ge1$ and $c$
such that $c_j=c$ for $j\ge L$. Call these layers \emph{stable}
and the layers $1,\ldots,L-1$ \emph{early}. At depth $t\ge L$
the stable rows are $1,\ldots,t-L+1$. We take the $c$ critical
components in row 1 of $K_L$ as our \emph{types}.

\begin{lem}[Identification of types]\label{types}
In every stable layer there is exactly one critical component of
each type. Its type is its projection onto the $L$ consecutive
rows beginning at its first difference.
\end{lem}
\begin{proof}
For first difference in row $i$, retain rows $i,\ldots,i+L-1$.
Restrict the interval lift to first difference exactly $i$ above
and exactly 1 below. Whether that difference stays at the first
retained row is determined by the edge downstairs, so this is still
a lift. Every base critical component has a critical lift, and each
upstairs critical component projects onto one of them by
Lemma~\ref{lift}. Both counts are $c$. This gives the asserted
bijection on components.
\end{proof}

Call $(a,b',g)$ a link if the component of type $a$ in a stable
row $i$ can reach a \emph{distinct} component of type $b'$ in a
stable row $i+g$ for some $i,t$. We allow $g=0$ for distinct types.
A positive gap can link a type to itself.

\begin{lem}[Position of a link]\label{links}
A link of gap $g$ occurs wherever both rows fit in the stable range
if it occurs at all. Equivalently it is present in rows $1,1+g$ of
$K_{L+g}$.
\end{lem}
\begin{proof}
Use the interval $[i,i+g+L-1]$. The extra $L-1$ rows beyond the
target are needed to read its type. The connecting path cannot
leave the interval and return. Projection onto $K_{L+g}$
takes both critical components onto critical components and commutes
with taking their two type windows. The projected components are
distinct by their rows or their types. Conversely lift the minimal
connection from the specified critical source. By Lemma~\ref{lift}
it reaches a critical component over the target. Its row and type
specify it uniquely by Lemma~\ref{types}.
\end{proof}

\pdfbookmark[3]{Example. Reading the two type windows}{read10}For instance, take $t=8$, $L=3$ and a proposed link from row 2
to row 4. Each type window extends two rows below its start.
\begin{center}
\begin{tabular}{@{}l*{8}{c}@{}}
\toprule
Row $i$ & 1&2&3&4&5&6&7&8\\
Layer $j$ & 8&7&6&5&4&3&2&1\\
\midrule
Source window & &\multicolumn{3}{c}{rows 2--4}&&&&\\[-2pt]
\cmidrule(lr){3-5}
Target window & &&&\multicolumn{3}{c}{rows 4--6}&&\\[-2pt]
\cmidrule(lr){5-7}
Interval retained & &\multicolumn{5}{c}{rows 2--6}&&\\
\bottomrule
\end{tabular}
\end{center}
The gap is two, yet the comparison needs five rows. Keeping just
rows 2--4 would remove the last two rows of the target window.

\subsection{A budget for visits}

On the $c$ types form a graph $W$. Draw an edge $a\to b'$ when
a link exists, weighted by the least attainable gap $w(a,b')$.
Use $w$ with arguments for this weight and $w$ alone for the rule
span. Replacing parallel costs by their minimum preserves
reachability. Any walk using other costs can take the cheaper edges
without losing visits. Conversely the least costs are attained.
The same replacement on closed walks preserves the minimum cycle mean.

For an integer budget $T\ge0$, let $B_a(T)$ be the maximum number
of vertex visits, repetitions included, on a walk of total weight
at most $T$ ending at $a$, starting anywhere. A singleton scores one.
Set $B(T)=\max_a B_a(T)$ and use $B_a(T)=-\infty$ for $T<0$.
Let $K=\sum_{j<L}c_j$ count the early components.

\begin{prop}[Stable visits]\label{walk}
The zero-weight edges form an acyclic graph. For $t\ge L$ the
maximum number of stable critical visits on a path in $K_t$ equals
$B(t-L)$. In particular
\[
                         B(t-L)\le h_t\le B(t-L)+K.
\]
\end{prop}
\begin{proof}
A zero edge records reachability between distinct critical components
in row 1 of $K_L$. A cycle would identify them. One may order the
vertices by the number of strict predecessors under zero-edge
reachability, breaking ties arbitrarily. Along a zero edge the set
of predecessors strictly increases. A walk with budget $T$ uses at
most $T$ positive edges and between them at most $c-1$ consecutive
zero edges. Thus the maxima exist.

Record the successive stable critical visits of a path. Each pair
is linked, and the minimum costs sum to at most the actual displacement,
which is at most $t-L$. In the other direction start an optimal
walk at row 1 and increase the row by the cost of each edge.
Lemma~\ref{links} supplies a path for every segment. Consecutive
segments can be joined within the unique component at their shared
endpoint. A repeated physical component would require a zero cycle.
The path may visit additional components, so this gives the required
lower bound. At most $K$ further critical visits are early. Now use
Proposition~\ref{height}.
\end{proof}

\pdfbookmark[3]{Example. Why the endpoint matters}{read11}For example, in an abstract graph with two types $a,b'$ and just
the two edges $a\to b'$ of weight zero and $b'\to a$ of weight
three, the first two visits are free. Each further pair costs three.
Thus $B(T)=2+2\lfloor T/3\rfloor$. The walk may return to its
starting \emph{type} at a different row. The endpoint matters even
at budget zero. The walk $a\to b'$ gives $B_{b'}(0)=2$, whereas
$B_a(0)=1$. If an exit requires ending at $a$, using $B(0)$ would
count one visit too many. We make no claim that a cellular automaton
realizes this graph.

\begin{prop}[Slope]\label{cycle}
If $W$ is acyclic, $h_t$ is eventually constant. Otherwise let
$\mu$ be the minimum, over directed cycles, of total weight divided
by edge count. Then $\mu>0$ and
\[
     h_t=t/\mu+O(1),\qquad \gamma=1/\mu=p/q,\qquad
     \gcd(p,q)=1,\qquad 1\le p\le c .
\]
\end{prop}
\begin{proof}
If $W$ is acyclic then $B(T)\le c$. By Propositions~\ref{height}
and~\ref{walk} the heights are bounded nondecreasing integers.

Otherwise use the classical minimum cycle mean of
Karp~\cite[Thm.~1]{karp}. Decomposition of closed walks into simple
cycles shows that the least mean is realized on a simple cycle,
say with $r\le c$ edges of total cost $d>0$ by zero-edge acyclicity.
Repeating this cycle gives the lower bound in
\[
                1+r\lfloor T/d\rfloor\le B(T)\le c+T/\mu .
\]
For the upper bound delete cycles from a walk of cost at most $T$.
There are at most $T/\mu$ deleted edges and at most $c-1$ edges
on the remaining simple path. Proposition~\ref{walk} now gives
the estimate. The reduced numerator of $r/d$ is at most $r$.
\end{proof}

\begin{cor}[Immediate stability]\label{stableC}\leavevmode\pdfbookmark[3]{Corollary 9.7. Immediate stability}{read12}%
Collision additivity at every fixed depth suffices to take $L=1$
and gives $h_t=B(t-1)$ exactly. With one type this gives the gap law.
\end{cor}
\begin{proof}
Proposition~\ref{uniform} gives $c_j=c_1$ for every $j$. Now $K=0$.
A single type has either no edge or a loop of positive minimum cost.
\end{proof}

\section{From a slope to an eventual translation}\label{periodic}

The bound in Proposition~\ref{walk} allows a bounded discrepancy
between $h_t$ and $B(t-L)$. Even an integer sequence with bounded
deviation from a line can fluctuate aperiodically. We need to
locate the last stable component from which a path can collect a
prescribed number of early visits. The position of that component
determines the remaining budget for the stable part of the path.

\subsection{Keeping the bottom of the stack fixed}

\begin{lem}[Suffix projection]\label{suffix}
Assume $\rho>0$. Restrict first differences to the last $r$ rows
of $K_t$, $1\le r\le t$, and project to those rows. This gives a
bijection of critical components in each retained layer with those
of $K_r$, preserving reachability in both directions. No stability
assumption is needed.
\end{lem}
\begin{proof}
The interval lift preserves the layer number $j=t-i+1$, since the
bottom row stays fixed. By Lemma~\ref{lift} the map is onto on
critical components, and by Proposition~\ref{convex} the count
in layer $j$ is $c_j$ on both sides. Each critical lift is therefore
unique. A path between retained components stays in the suffix.
Project it for one implication and apply Lemma~\ref{lift} for
the other. Joining inside a shared component lifts a whole chain.
\end{proof}

Resume the boundedness assumption of Section~\ref{stable}. For each
type $a$ put $m(a,0)=L$. For $1\le k\le K$, let $m(a,k)$ be the
least $j\ge L$ for which the critical component of type $a$ in
row 1 of $K_j$ can visit at least $k$ distinct early critical
components along one path starting there. Further stable visits on
the way are allowed. Set $m(a,k)=\infty$ if no such $j$ exists.

\pdfbookmark[3]{Proposition 10.2. Exact tail formula}{read13}\begin{prop}[Exact tail formula]\label{tail}
For every $t\ge L$,
\[
 h_t=\max\left\{h_{L-1},\
       \max_{\substack{a,\ 0\le k\le K\\ m(a,k)\le t}}
          \bigl(B_a(t-m(a,k))+k\bigr)\right\}.
\]
\end{prop}
\begin{proof}
Consider a path with no stable critical visits. If $L=1$ there
are no early layers, so it makes zero critical visits. If $L>1$,
from its first early critical visit onward it stays in the last
$L-1$ rows. Lemma~\ref{suffix} bounds the number of such visits
by $h_{L-1}$, and the same bound is immediate if there are none.
Conversely, $h_{L-1}\le h_t$ by Proposition~\ref{height} for $L>1$
and by $h_0=0$ for $L=1$.

Now suppose the path visits a stable critical component. Consider its
last such visit. Let its layer be $j$,
its type $a$ and the number of subsequent early critical visits $k$.
Projecting the last $j$ rows to $K_j$ preserves the type and these
visits. Hence $m(a,k)\le j$. The stable part ends at row $t-j+1$,
so its displacement is at most $t-j$. The walk bound with that
endpoint gives at most $B_a(t-j)\le B_a(t-m(a,k))$ stable visits.

Conversely fix a finite $m=m(a,k)\le t$. Choose a walk ending at
$a$ with $B_a(t-m)$ visits, of actual cost $s\le t-m$. Place its
\emph{last} vertex in layer $m$, so the first is in layer $m+s\le t$.
Use the minimum gaps between successive vertices. As in
Proposition~\ref{walk} this realizes all the designated visits, with
the final component of the prescribed type. By Lemma~\ref{suffix}
the witnessing chain in $K_m$ lifts to the last $m$ rows of $K_t$.
It starts in that same component, so we may join the paths. The
$k$ early components are new visits. Extra stable visits only help.
The argument for $k=0$ needs no continuation.
\end{proof}

This placement leaves unused rows at the top if necessary. Starting
every walk at the top would require a justification that exits to the
early layers remain available after increasing their starting layer.
The formula needs no such monotonicity.

\subsection{Walks with a specified endpoint}

For the next two lemmas consider any finite weighted directed graph
$W$ with nonnegative integer weights, acyclic zero edges and at least
one cycle. Use the same budget convention and let
$\gamma=1/\mu=p/q$ in lowest terms, where $\mu$ is its least cycle
mean. Call a vertex \emph{fast} if it is reachable from a cycle of
mean $\mu$, allowing a path of length zero.

\begin{lem}[Endpoint growth]\label{endpoint}
For a fast vertex $a$, $B_a(T)=\gamma T+O(1)$. For every other
vertex $a$ there is $0\le\gamma_a<\gamma$ such that
$B_a(T)\le\gamma_a T+O(1)$.
\end{lem}
\begin{proof}
Cycle deletion as in Proposition~\ref{cycle} gives the common
upper bound. For a fast vertex reserve the cost of a fixed path
to it from a minimizing cycle. First run that cycle as often as
the remaining budget permits and then take the reserved path.
The unused amount is bounded by the cycle cost.

For any other vertex restrict to those vertices from which it is
reachable. If this graph is acyclic the number of visits is bounded.
Otherwise its least mean is strictly larger than $\mu$, since there
are finitely many simple cycles and none minimizes in $W$. Use the
reciprocal of this larger mean in the deletion bound.
\end{proof}

Eventual periodicity after a linear correction is classical in
max-plus algebra. For the general unary series result see
Gaubert~\cite[Thm.~7]{gaubert}, including the attribution there
to Moller. Here alternatives take a maximum, visits contribute
additively and edge costs consume units of budget. Indeed one
can initialize at every endpoint with the best score of a path
of cost zero, including its initial visit. Combine each positive
edge with each possible subsequent zero-cost path and award one
point per edge traversed. Split the positive cost into unit steps
with private intermediate states and pay the reward on the last
step. Allow zero-reward unit waits at original vertices. At an
original endpoint the optimum after exactly $T$ steps is then
$B_a(T)$, by removing waits in one direction and padding in the
other. The weak stabilization condition in the cited result holds
here since two affine scores are eventually ordered. The graph may be reducible. We give a direct
argument showing why all the fast endpoints admit a common shift.

\pdfbookmark[3]{Lemma 10.4. Common translation}{read14}\begin{lem}[Common translation]\label{recurrence}
There exists an integer $P\ge1$, divisible by $q$, such that
for all fast $a$ and all sufficiently large integers $T$,
\[
                 B_a(T+P)=B_a(T)+pP/q.
\]
\end{lem}
\begin{proof}
Split off the last edge. For $T\ge0$ this gives
\[
 B_a(T)=\max\left(\{1\}\cup
       \{B_u(T-w(u,a))+1:u\to a\}\right).
\]
Use a topological order of the zero edges to evaluate terms with
unchanged budget. There is a largest positive weight $d$ since
every cycle has positive total weight. Each fast vertex has a fast
predecessor, either on a minimizing cycle or on a path from one.
By Lemma~\ref{endpoint}, beyond a common threshold at least $d$,
the singleton term and every term from a nonfast predecessor are
strictly smaller than the optimum at a fast target. Only finitely
many fixed shifts are involved.

For fast $a$ let $D_a(T)=qB_a(T)-pT$. These are bounded integers.
The recurrence after the threshold reads
\[
 D_a(T)=\max_{\substack{u\to a\\u\ {\rm fast}}}
           \{D_u(T-w(u,a))+q-pw(u,a)\}.
\]
The most recent $d$ vectors of fast values determine the next vector,
using the zero-edge order within the new vector. This is a fixed
transition on a finite set of attainable states. Two states repeat,
and from then on the sequence is periodic with some period $P$.
Restoring the linear part gives the asserted translation. Integrality
implies $q\mid pP$, hence $q\mid P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{second}]\label{period}\leavevmode\pdfbookmark[2]{Proof of Theorem 1.3}{read15}%
The multiplicity increment at $\rho$ is $c_j$ by
Propositions~\ref{layer} and~\ref{convex}. The fixed-depth estimate
and existence of the slope follow from Proposition~\ref{height}.
Under boundedness choose $L$ as above. In the acyclic case
Proposition~\ref{cycle} gives the result with $P=1$ and $J=0$.

Otherwise Proposition~\ref{cycle} identifies the height slope with
the walk slope $\gamma=p/q$. The maximum in Proposition~\ref{tail}
includes a fast term with $k=0$. By Lemma~\ref{endpoint}, every
nonfast term with a finite shift, and the constant $h_{L-1}$,
eventually fall strictly below it. There are only finitely many
finite $m(a,k)$. Take the depth large enough that all their terms
are available and every remaining argument is beyond the threshold
in Lemma~\ref{recurrence}. Each remaining term gains the same
integer $J=pP/q$ at a shift by $P$. Their maximum gains exactly
that amount. Corollary~\ref{stableC} supplies the sufficient
condition in terms of collisions.
\end{proof}

For a fixed horizon $T$, Theorem~\ref{main} reduces joint additivity
to comparing finitely presented languages. In Theorem~\ref{second},
a long run of equal $c_j$ does not by itself establish boundedness
of the entire sequence. Once a stabilization index $L$ is known,
Lemma~\ref{links} decides whether two specified types are linked
at gap $g$ by examining $K_{L+g}$. The proof gives no
general cutoff for ruling out a link at every gap or deciding that $m(a,k)=\infty$,
and it need not give the least period $P$. The estimates for ring width
and scan length hold at fixed depth.

\section{Proof checks and reproducibility}\label{sec:formal}
Lean~4.24.0 checked formal statements corresponding to the results on joint additivity and the growth of the Perron index, including Theorems~\ref{main} and~\ref{second}, locally with Mathlib at commit \texttt{f897ebcf72cd16f89ab4577d0c826cd14afaafc7}.

The formal proofs sometimes use different calculations. The correspondence concerns the mathematical statements. The prose, historical comparisons and bibliography are outside the formal checks.

\sub{Scope of the checks}A separate AI evaluation compared the statements with the intended claims, reviewed assumptions and replayed the proofs in a clean build on the same installed kernel and cached dependencies. The reported axioms were confined to propositional extensionality, classical choice and quotient soundness. This gives no independent kernel certification. The finite computation in Section~\ref{failure} checks the four powers in the table by enumerating reachable sets. The limiting estimates rely on the proofs.

\sub{Supplement}The accompanying \href{https://github.com/Kvitorm/spectral-evolution/releases/tag/v1.0.0}{source files} map the numbered results to Lean declarations and include the finite checks. The 167 proof modules and the final import check compiled in a clean project using Lean~4.24.0 and the pinned, precompiled dependencies. The import check printed the terms and axiom dependencies of 405 declarations.

\begingroup\parfillskip=0pt plus .64\linewidth
\sub{Contributions and AI use}Eirik Str{\o}m directed the project, designed the research workflow and coordinated the work. OpenAI's ChatGPT and Codex systems developed the mathematical arguments, surveyed prior work, wrote the code and Lean proofs, ran the computational checks and drafted the manuscript. The models used included GPT-6.2 and GPT-6.3.
\par\endgroup
\clearpage

\pdfbookmark[1]{References}{read17}
\end{document}